\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sgn}{\operatorname{sgn}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\hypersetup{pdfauthor={Junho Yeo},pdftitle={The permutation group and memory of anchored Kempe exchanges}}
\begin{document}

\title[Permutation groups and memory of Kempe exchanges]{The permutation group and memory\\ of anchored Kempe exchanges}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{21 December 2026}
\thanks{Preprint. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
Suppose that the anchors of a finite graph induce a connected subgraph containing an edge. Identify proper $q$-colourings that agree at every anchor after every common word of anchored Kempe exchanges. For $q\ge3$, even words act doubly transitively on each orbit of the resulting classes. On an orbit of size $M$, an online simulator with fewer than $M$ states cannot beat uniform guessing for any surjective output map, in the worst case over all inputs and word lengths. For $q\ge4$, even words induce the direct product of alternating groups on the orbits. We determine the possible signs of arbitrary words. For one ordered edge we obtain a coverage formula for online prediction across orbits and a sampling formula on one orbit when a decoder receives the word after encoding. With four colours and 17 bits on a 21-vertex disk, the two edge optima are $1/12$ and $0.90945349\ldots$, respectively. The online optimum for the entire rim is $1/60$.
\end{abstract}
\maketitle

\section{Commands, states and paired control}
Fix $q\ge3$ labelled colours and a finite graph admitting a proper colouring. The anchors $B$ induce a connected graph containing an edge. The command $T_{u,ab}=T_{u,ba}$, at $u\in B$ with $a\ne b$, swaps labels $a,b$ on the bichromatic component containing $u$; if the label at $u$ is outside the pair, the command does nothing. Each command is an involution. We consider all words including the empty one. We compose permutations right to left, but describe procedures in execution order.

We observe the ordered list of anchor colours. Two colourings are equivalent if their anchor lists agree after every common word. Prepending a command to each test word shows that the command induces an involution on the set $X$ of equivalence classes. We call these classes states. The empty word ensures that the anchor colours of a state are well-defined. Write $\Gamma$ for the group induced on $X$ by all words and $H$ for the subgroup induced by even-length words. Let $X_1,\ldots,X_l$ be the $\Gamma$-orbits and $m_i=|X_i|$. For an ordered anchor edge $e=(u,v)$ put $\pi_e(x)=(x(u),x(v))$. This label takes $d=q(q-1)$ possible values. Even when only $\pi_e$ is requested, commands at all anchors remain available.

\begin{theorem}[Common words and the image]\label{th:image}
For $q\ge3$, both $\Gamma$ and $H$ act doubly transitively on each $X_i$ and transitively on each $X_i\times X_j$ with $i\ne j$, using one common word on both entries. Each $m_i$ is divisible by $d$. For $q\ge4$,
\[
 H=\prod_i\Alt(X_i),\qquad
 \Gamma=\left\{(g_i)\in\prod_i\Sym(X_i):\ \exists\,s\in\{0,1\},\quad
 \sgn(g_i)=(-1)^{s m_i/q}\ \forall i\right\}.
\]
In particular the image on a single orbit is alternating if $m_i/q$ is even and symmetric otherwise. The signs across different orbits are not separate choices.
\end{theorem}

Kempe equivalence asks whether a sequence of exchanges takes one colouring to another \cite{kempeBonamy}. Here the same word must act on two colourings. In the terminology of permutation automata, we study the pair digraph \cite{kempeGonze}, keeping the pairs ordered \cite[Section 2.6]{kempeACS}. Section~\ref{sec:comparison} compares the command matchings with the generators of colouring groups \cite{kempeAW}, Biggs tree groups \cite{kempeCashen} and toggle groups \cite{kempeStriker,kempeBloom}. We assume neither planarity nor observation of the entire colouring.

\subsection{Control at a single edge}
Let $H_e$ be the group generated at $u,v$ alone, without a length restriction. Each command at these ends permutes the projected labels. When both labels lie in the pair, either end selects exactly the same component because the ends are adjacent. If just one end lies in the pair, a command there changes only that entry of the projected label. A command inactive at its anchor fixes the whole state, not just the projection. The graph of possible non-loop moves on ordered distinct labels has degree $2(q-2)+1$: swap, or replace either entry by a spare label. It is connected by setting the first entry, swapping if necessary, then setting the second. Each move lifts from every state above its source. Thus every $H_e$-orbit projects onto all $d$ labels, with equal fibre sizes. This proves divisibility, also on a union of local orbits such as $X_i$.

\begin{lemma}[An independent step]
Suppose a command at an end of $e$ takes $x$ to $x'$, and $\pi_e(y)$ differs from both $\pi_e(x)$ and $\pi_e(x')$. A common word at the two ends sends $(x,y)$ to $(x',y)$.
\end{lemma}
\begin{proof}
Omit idle steps. Orient $e$ so the command at $u$ exchanges $a=x(u)$ with $b$. Write $c=x(v)$. If $c=b$, the two excluded labels are $(a,b),(b,a)$. Some end of $y$ therefore lies outside $\{a,b\}$. Anchor there to obtain the identical exchange on $x$ and no change on $y$.

Now suppose $c\notin\{a,b\}$. If $y(u)\notin\{a,b\}$, the original command works. Otherwise $y(v)\ne c$ by the two exclusions. If necessary, at $v$ exchange $y(v)$ with the member of $\{a,b\}$ other than $y(u)$. This preparation avoids both $c$ and $y(u)$, so it is idle on $x$ and keeps the colour of $u$ in the second state unchanged. The second edge now carries the pair $a,b$. Execute $T_{u,ab}$ and then $T_{v,ab}$. On the second state these cancel on the entire component. On the first, $v$ stays at $c$ and the second command is idle. Undo the preparation, still idle on the first state. No fourth label is required. Interchanging the two states gives the symmetric assertion.
\end{proof}

\begin{lemma}[Local product]
For any two $H_e$-orbits $C,D$, possibly equal, every pair in $C\times D$ with different projected labels belongs to one diagonal $H_e$-orbit.
\end{lemma}
\begin{proof}
First keep $y$ fixed and take an $H_e$-walk between any two allowed first states. Omit idle steps. The label of $y$ can occur on the walk only at isolated internal visits. Elsewhere the previous lemma implements each step. At a visit choose a neighbour of the forbidden label different from the preceding and following labels; the degree is at least three. Choose a lift $y'$ of that step from $y$. Move the second state to $y'$ by the symmetric lemma, make the two prescribed first-state steps while restoring $y'$ each time, then move $y'$ back to $y$. These local detours also work if two visits are separated by just one state. Thus either coordinate can be changed while restoring the other, provided both resulting edge labels are different before and after the change. To connect $(x,y)$ to $(z,w)$, pass through $(x_*,y)$ and $(x_*,w)$ with $x_*\in C$ having a label different from both $y$ and $w$. Such a label is available.
\end{proof}

\subsection{Joining local products}
For $x\in X_i$ and $y\in X_j$, let $J_e(x,y)$ be the diagonal $\Gamma$-orbit containing all pairs in $(H_e x)\times(H_e y)$ with distinct edge labels. Such pairs exist by surjectivity, and Lemma 2 puts them in a single orbit. This defines $J_e(x,y)$ even if $x=y$, when $(x,y)$ itself cannot belong to it. If $e$ and $e'$ meet at $v$, choose $y'$ in the orbit of $y$ under commands at $v$ alone with $y'(v)\ne x(v)$. Then $(x,y')$ belongs to both $J_e(x,y)$ and $J_{e'}(x,y)$, so they coincide. By connectedness we may write $J(x,y)$ independently of $e$.

For any generator $T$, choose an anchor edge $e$ incident with its anchor. Since $T\in H_e$, we have $J(Tx,y)=J(x,y)$ and similarly in the other coordinate. Thus $J$ is constant on $X_i\times X_j$. Every pair whose anchor lists differ belongs to this orbit: take an anchor edge incident with a vertex where they differ. By definition, a common word takes any two distinct states to a pair with different anchor lists. This proves both transitivity assertions for $\Gamma$.

Each such orbit contains a pair agreeing at an anchor: on an incident edge take labels $(a,b)$ and $(a,c)$ for distinct $a,b,c$. The command at that anchor exchanging $b,c$ fixes both states. Conjugation gives an odd-length word fixing any prescribed pair in the orbit. We can therefore realise every transport of ordered pairs by an even-length word, also for $q=3$. Since $H$ is finite, padding with cancelling pairs gives representatives of one common positive length $L$ for all its elements.

\subsection*{One edge gives the same quotient.}
Keep all anchor commands but observe only $\pi_e$. Every orbit contains every ordered edge label. For two distinct classes, the pair transports just proved can therefore put them on different labels of $e$, whether or not they start in the same orbit. Conversely, different edge labels already distinguish the anchor lists. Thus changing the output to one edge does not change the state space, although it can change the optimal success probability.

\section{Identifying the permutation group for four or more colours}
\subsection{A word of order five and the fixed-point-ratio bound}
Fix a global orbit of size $M$ and three distinct colours $a,b,c$. Put $U=T_{u,ab}$, $V=T_{v,ac}$. Their non-loop projected edges form the following alternating path and isolated edges:
\[
 (a,b)\mathrel{\mathop{\longleftrightarrow}\limits^{U}}(b,a)\mathrel{\mathop{\longleftrightarrow}\limits^{V}}(b,c)
 \mathrel{\mathop{\longleftrightarrow}\limits^{U}}(a,c)\mathrel{\mathop{\longleftrightarrow}\limits^{V}}(c,a).
\]
For each colour $t$ outside this triple the single edges are $(a,t)$ to $(b,t)$ and $(t,a)$ to $(t,c)$. All remaining vertices are isolated. Each active edge is a bijection of fibres and idle commands fix their fibres pointwise. Each path therefore lifts to disjoint paths, with inverse steps taking precisely the same edges back. In particular $P(a,b,c)=(UV)^2$ acts as $M/d$ disjoint five-cycles, fixing everything else. The product $UV$ has order ten for $q\ge4$; $P$ has order five and
\[\operatorname{fpr}(P)=1-5/d\ge7/12>1/\sqrt6.\]

Double transitivity implies primitivity. Burness and Guralnick \cite[Corollary 2]{kempeBG} now give containment of a product of alternating groups in a wreath product acting on tuples of subsets. More than one coordinate would preserve Hamming distance, contradicting double transitivity. In a single coordinate with both subset and complement of size at least two, intersection size gives the same contradiction. What remains is the natural action on points or their complements, giving $\Alt(M)$ in the image. For $q\ge5$ a generator itself has prime order two and fixed-point ratio $1-2/q\ge3/5>1/\sqrt3$, so even the five-cycle word is unnecessary for this deduction.

\subsection{An elementary alternative}
For a fourth colour $h$ set $P=P(a,b,c)$ and $Q=P(h,b,a)$. The two paths share just the label $(b,a)$. Each lifted cycle in $P$ meets exactly one from $Q$ at one point $w$, and vice versa. Thus $PQP^{-1}Q^{-1}$ is a product of $M/d$ disjoint triples $(w,Pw,Qw)$. This is not the commutator of $U$ and $V$, which is the five-cycle word itself.

The Liebeck--Saxl bound \cite[Theorem 7.2]{kempeEFK} applies since $3M/d\le M/4<M/3$. We give a direct argument without the classification of finite simple groups. The first estimate is Bochert's minimal-degree argument in probabilistic form \cite[proof of Theorem~3.1]{kempeBochert}. The product of triples above lets us exclude equality at $M=4s$.

Let $s$ be the least support size of a nonidentity permutation in the image, so $s\le3M/d$. Take a minimiser $\sigma$ with support $A$ and $y=\sigma x\ne x$. Choose a uniform conjugate $\tau$ of $\sigma$, conditioning on $x$ belonging to its support $T$. By double transitivity each other point is in $T$ with probability $p=(s-1)/(M-1)$. Write $I=A\cap T$ and $Y=\ind[y\in T]$. The disagreement set of $\sigma\tau$ and $\tau\sigma$ lies in
\[ I\cup\sigma^{-1} I\cup\tau^{-1} I. \]
Indeed a point in just one support must map into the other for the products to differ. The size of this set of disagreements equals the commutator support size. If $Y=0$, the products disagree at $x$ because $\tau$ moves $x$ but fixes $y$. If $Y=1$, then $|I|\ge2$. Hence
\[
 s(1-Y)\le3|I|-6Y,\qquad \E|I|=1+(s-1)p.
\]
Taking expectations yields $(s-3)(M-4s)\le6$. If $s\ge4$ and $q\ge5$, then $M\ge20s/3$, impossible. If $q=4$ and $M>4s$, then $12\mid M$ gives a gap of at least four (at least eight for $s=4$), again impossible. Only $M=4s$ with $3\mid s$ remains when $s\ge4$.

In this last case take the displayed product of triples for $\sigma$. Then $s\ge6$, and $z=\sigma^{-1}x$ differs from both $x$ and $y$. Suppose $Y=1$ and $I=\{x,y\}$. Now $\tau$ fixes $z$ but moves $\sigma z=x$, so the products disagree at $z$. Yet $x$ lies in both $I$ and $\sigma^{-1}I$, giving at most five disagreements, a contradiction. Thus $Y=1$ implies $|I|\ge3$. We can strengthen the pointwise estimate to $s(1-Y)\le3|I|-9Y$. Taking expectations now gives
\[
 (s-3)(M-4s)+3(s-1)\le6,
\]
which excludes $M=4s$.

Consequently $s\le3$. A transposition gives all transpositions by double transitivity. For a 3-cycle the conjugate triples cover all pairs and form a connected hypergraph. They generate the alternating group: start with one triple and enlarge a set on which all even permutations are already generated. A triple meeting the set in two points adds the third by conjugation and inversion, since the alternating group on at least three points is transitive on unordered pairs. If it meets the set in one point, replace that point by another old point by conjugation. The two triples so obtained generate the alternating group on their four points by the preceding case. This supplies a triple with two old points and one new one, then adds the other new point. Connectivity finishes the enlargement.

\subsection{Independence across orbits}
A generator has $m_i/q$ transpositions on $X_i$, since its anchor is active on $2m_i/q$ states. The even-word group projects into each $\Alt(X_i)$ and contains the commutator subgroup of $\Gamma$. Its projections are therefore onto those alternating groups, by perfectness. By Scott's lemma \cite[Lemma 2.2]{kempeScott}, a subdirect product of nonabelian simple groups is full unless at least two factors are linked by an isomorphism. Indeed, one can induct on the number of factors: if the projection away from the last is full, the kernel in the last factor is either full or trivial. In the trivial case a surjection from the preceding product onto a simple group factors through one factor, since the factor images are commuting normal subgroups.

A link requires equal degrees $m\ge12$ by the group orders. We show that such a link contradicts transitivity on the product. First, any isomorphism of the two alternating groups preserves single 3-cycles. Indeed, the symmetric centraliser of a product of $j$ disjoint 3-cycles has size $C_j=3^j j!(m-3j)!$ by permuting the cycles, rotating them and permuting the fixed points. Its alternating centraliser has size between $C_j/2$ and $C_j$. For $j=2$, $m\ge12$ gives $2C_j<C_1$. For $j\ge3$, use $2\cdot3^j j!<3(3j-3)!$ and $(3j-3)!(m-3j)!\le(m-3)!$. The first inequality starts at $j=3$ and persists because $(3j-2)(3j-1)(3j)>3(j+1)$. Among nonidentity elements of order three, single 3-cycles therefore have strictly largest centralisers.

Fix a point $x$ in the first factor. The $(m-1)(m-2)$ oriented 3-cycles through $x$ are permuted by conjugation by its stabiliser. Their images have supports of size three. If the linked group were transitive on the product, this stabiliser would act transitively in the second factor. Each point there would then lie in equally many image supports, counted with multiplicity. This forces $m\mid 3(m-1)(m-2)$, hence $m\mid6$, impossible. Thus no two factors are linked. The common sign rule and the presence of every even tuple give the full image in Theorem~\ref{th:image}.

\subsection{Comparison with other generating involutions}\label{sec:comparison}
At an ordered edge label $(a,b)$, the two commands for $a,b$ anchored at opposite ends make the same exchange. At $(a,c)$ with $c\notin\{a,b\}$, only the first is active. Hence distinct command matchings can share an edge. The natural multigraph is not itself the properly edge-coloured simple graph of Adenbaum and Wilson \cite{kempeAW}. To examine the hypotheses of their Theorems 3.9 and 4.18, take all vertices of $K_4$ as anchors with four colours. A removed active command can always be simulated on the current colouring by the same pair at the other vertex with a selected colour; an idle command can be omitted. Thus deleting any one command leaves the graph connected, so there is no one-colour cut.

A tree of whole command matchings, counting parallel edges, would use at most three matchings of six edges each on 24 states. If their colour-pair graph is disconnected, the component of the colour at each anchor is invariant. Keep one command active while interchanging two colours from different components on the other vertices to see disconnectedness even on the incident states. Thus three commands would be necessary and the colour pairs would form a tree. The 18 edges would require 19 incident vertices, leaving five inactive states. With at most two distinct anchors the inactive states pair off by swapping unused vertices. For three different anchors, disjoint pairs give a commuting square by activating both commands. Otherwise the three colour pairs form a star. Its centre must be at the unused anchor in an inactive state, with a derangement of the other three colours, giving two inactive states, not five. Direct enumeration checks all $24+276+2024=2324$ subsets. This rules out trees formed by these matchings, not by arbitrary generators.

Cashen \cite[Proposition 4.1 and Main Theorem]{kempeCashen} obtains double transitivity and an alternating or symmetric group for balls in regularly coloured trees. In our representation a spanning tree of full matchings would require $M/q$ to divide both $M$ and $M-1$, impossible. Finally, products of two individual binary coordinate toggles preserve fibres of size at most four after fixing the other coordinates \cite{kempeStriker,kempeBloom}. Their orders cannot be divisible by five. By contrast, the adjacent-anchor commands $U,V$ above satisfy $|UV|=10$. Thus the commands themselves cannot all be individual binary coordinate toggles.

\section{Online simulation on one orbit}

A simulator encodes the initial observable state before reading any command. It reads the word once, in order, and at every step, including immediately after encoding, it has at most $K$ internal states. The simulator may know the total length, use a shared seed and fresh independent private coins, and vary its transition kernels with time. Conditional on the length, the seed is independent of the initial state and the word. The simulator has no other persistent storage and receives no feedback about the true state. Its final answer depends only on its retained state, the length and its coins.

We maximise the worst-case probability of a correct final answer. We take the probability over the coins separately for each initial state and word, then the infimum over all initial states and all finite words. Equivalently, the simulator may choose a distribution over deterministic programs for each horizon. If the encoder receives a colouring, the same memory lower bounds follow by restricting the test to one representative per class.

\begin{theorem}[One orbit]\label{th:single}
Let $q\ge3$. On an orbit of size $M$, suppose the required answer is any surjective function $f$ of the final class with $r\ge2$ outputs. The optimal all-length guarantee is $1/r$ when $1\le K<M$, and one when $K\ge M$.
\end{theorem}

\begin{proof}
Uniform guessing and exact storage give the respective lower bounds. For the converse, choose the initial class uniformly and apply $T$ independent uniform elements of $H$, using the common-length representatives of Section 1. We first work under this law and fix the random tape. At block boundary $t$, let $X_t$ be the true class, $S_t$ the stored state and $V_t$ the conditional distribution of $X_t$ given $S_t$. The marginal distribution of $X_t$ is uniform, denoted by $u$. If $g$ is the next block permutation, then $S_t$ and $g$ determine $S_{t+1}$, since each $g$ has a fixed representative. Thus
\begin{align}
 V_{t+1}&=\E[gV_t\mid S_{t+1}],\label{eq:post}\\
 \E\norm{V_t}^2-\E\norm{V_{t+1}}^2&=\E\norm{gV_t-V_{t+1}}^2.\label{eq:loss}
\end{align}
Here the norm is Euclidean. The second equality is the orthogonal projection identity.

Let $W$ be the span of the values of $V_{t+1}-u$ that have positive probability before conditioning on $g$. Since their weighted mean is zero, $W\subseteq\mathbf1^\perp$ has dimension at most $K-1$. For each centred $v$, double transitivity makes the diagonal entries of $\E_g[(gv)(gv)^\top]$ equal, and the off-diagonal entries equal. The row sums vanish and the trace is $\norm{v}^2$, so the matrix equals $\norm{v}^2 P_{\mathbf1^\perp}/(M-1)$, with $P$ denoting orthogonal projection. Projecting \eqref{eq:post} onto $W$, conditioning first on $S_{t+1}$ for Jensen and then using independence of $g$ and $V_t$, gives
\begin{equation}\label{eq:contraction}
 \E\norm{V_{t+1}-u}^2\le\E\norm{P_Wg(V_t-u)}^2
 \le\frac{K-1}{M-1}\E\norm{V_t-u}^2.
\end{equation}
In fact the second-moment identity alone requires only transitivity on unordered pairs, since the matrix is symmetric.

Write $F_j=f^{-1}(j)$. For each $j$, give every outcome with $X_T\in F_j$ weight $M/(r|F_j|)$. These weights have mean one since $X_T$ is uniform, and they do not depend on the random tape. We evaluate success under this test distribution as a weighted payoff under the original law, retaining the block independence used above. Given the final stored state, the best conditional payoff is
\[
 \max_j\frac{M}{r|F_j|}\sum_{x\in F_j}V_T(x).
\]
At $u$ this is $1/r$, and the excess over $1/r$ is at most $(M/r)\norm{V_T-u}$. For $K<M$, \eqref{eq:contraction} and Cauchy--Schwarz show that the expected excess tends to zero uniformly in the tape and the horizon-dependent rules. Averaging over tapes preserves the bound. The guarantee over all finite words cannot exceed the test average for any $T$, hence is at most $1/r$.
\end{proof}

\subsection*{Comparison with coset tracking.} Benenson's conditional simulation \cite[Theorem~1 and Proposition~4]{kempeBenenson} also gives the all-length obstruction. Start with a uniform element of $H$ acting on a fixed point of the orbit and use the independent blocks above. The first element supplies the initial point; the last block and readout can be combined. The output law given the final group product is uniformly approximated, as the number of blocks grows, by a mixture of decoders of cosets $gJ$ with $[H:J]\le K$. For $K<M$ every such $J$ is transitive on this orbit: otherwise a nonzero centred $J$-invariant vector would have at most $K$ translates of mean zero, spanning dimension at most $K-1$, contrary to the rank $M-1$ of its second moment above. Given a coset, the final point is therefore uniform. The same fibre weights give payoff $1/r$ for each decoder, and the approximation error tends to zero. Equation~\eqref{eq:contraction} gives a direct finite-horizon estimate.

\subsection*{Deterministic and randomised simulation.} By Davies \cite[Corollary 1]{kempeDavies}, primitivity implies deterministic minimality for every nonconstant binary observation on an orbit. Primitivity alone does not give Theorem~\ref{th:single} for general permutation automata. Consider $S_5$ acting on the ten two-element subsets of $\{1,\ldots,5\}$, with output indicating membership of $1$. Both nontrivial orbital graphs are connected: two disjoint pairs have a common neighbour in the graph of intersection in one point, and two intersecting distinct pairs have a common disjoint neighbour. An invariant equivalence containing either relation is therefore universal. The action is primitive, so deterministic simulation requires all ten states. A randomised simulator can track a uniformly chosen member of the initial pair using five states; compare Benenson's member-selection problem \cite[Proposition~5]{kempeBenenson}. It answers yes if the tracked point is $1$ and otherwise answers yes with probability $1/3$. Its success probability is $2/3$ on every input.

\subsection*{Probabilistic automata.} Rabin's isolated-cutpoint theorem \cite{kempeRabin} gives a deterministic simulation but allows an increase in the number of states. The exact bounds for unary automata \cite{kempeMPP} concern a single input letter, and stable branching programs \cite{kempeStable,kempePartial} impose a common transition rule across levels. In~\eqref{eq:contraction} the transition rule may depend on both the position and the total word length.

\section{Several orbits with one observed edge}
For the remainder take $q\ge4$. Predict the label of one fixed ordered anchor edge $e$; all anchor commands are allowed. Put $d=q(q-1)$. Define the feasible collections and maximal minimum coverage by
\[
 \mathcal F_K=\left\{J\subseteq[l]:\sum_{i\in J}m_i\le K\right\},\qquad
 \tau_K=\max_{\mu\in\Delta(\mathcal F_K)}\min_{i\in[l]}\Pr_{J\sim\mu}(i\in J).
\]
In this fractional coverage problem \cite{kempeHojny}, the cost of selecting orbit $i$ is its full size $m_i$. In particular $\tau_K=0$ if any $m_i>K$.

\begin{theorem}[Several orbits]\label{th:several}
For $K\ge1$, optimal worst-case online success for the ordered edge, over all finite words, is
\[ \frac1d+\left(1-\frac1d\right)\tau_K . \]
\end{theorem}
\begin{proof}
Use shared randomness to sample $J$ from an optimal distribution in the definition of $\tau_K$. Track each selected orbit exactly in its own slots. For an unselected input orbit, initialise to a uniform state of any selected orbit instead. It remains uniform under every fixed word, so its balanced edge label gives success $1/d$ without reserving an extra slot. If $J$ is empty guess uniformly.

For the upper bound take minimax weights $\alpha_i\ge0$, $\sum_i\alpha_i=1$, for which $\max_{J\in\mathcal F_K}\sum_{i\in J}\alpha_i=\tau_K$. Choose the initial orbit with these weights, then the class uniformly inside it. Apply $T$ independent uniform blocks of $H=\prod_i\Alt(X_i)$ in their common-length representations. At each horizon it suffices to upper-bound the best deterministic average against this fixed test, since a mixture cannot improve that average.

Choose a sequence of horizons tending to infinity along which the optimal deterministic averages approach their limsup. For each such program the posterior identity \eqref{eq:loss} applies to the new prior. Total expected loss is at most one, so at some deterministic cut $t<T$ the expected loss is at most $1/T$. Write the distribution of $V_t$ as $w_s$ on profiles $v_s$, and enumerate possible next posteriors as $c_u$, padding both lists to size $K$ with repeated points and zero masses as needed. Then
\[
 \sum_s w_s\frac1{|H|}\sum_{g\in H}\min_{u\le K}\norm{gv_s-c_u}^2\le 1/T.
\]
Take a convergent subsequence of these finite arrays by compactness. For each limiting profile of positive weight the whole $H$-orbit of that vector is among the at most $K$ limiting centres.

Call $i$ active for a profile if its coordinates on $X_i$ are not all equal. If active, it has at least $m_i$ distinct translates on that block. Indeed its stabiliser in $\Alt(X_i)$ is proper. The action on cosets is faithful by simplicity, and a smaller degree cannot accommodate $m_i!/2$ elements. For one profile with nonempty active set $I$, independence of the alternating factors gives at least $\prod_{i\in I} m_i\ge\sum_{i\in I}m_i$ translates. Count each distinct profile orbit only once. These sets of translates are disjoint and all lie in the centres. Hence the union $J$ of all positive-weight profiles' active sets has total cost at most $K$. For the analogous additivity of the minimal faithful permutation degree of products of simple groups, see \cite{kempeEP}.

At the chosen cut reveal all remaining blocks. They are independent of the past, so expected success is at most the weighted average of the continuous function
\[
 v\longmapsto\max_{g\in H,\ j}\sum_{x:\pi_e(gx)=j}v_x .
\]
At each limiting profile the inactive blocks outside $J$ contribute exactly $v(X_{J^c})/d$, writing $X_J=\bigcup_{i\in J}X_i$. The other contribution is at most $v(X_J)$. At every cut the barycentre of the posterior is the invariant initial prior. Taking the limit gives an upper bound of $1/d+(1-1/d)\sum_{i\in J}\alpha_i$, as required. The limit bounds the guarantee over all lengths, not the optimum at any prescribed short horizon.
\end{proof}

\section{A decoder with the whole word}
On one orbit of size $M$, the encoder sees the initial state and may know the word length. It sends one of $K\ge1$ messages before seeing any command. Only the decoder receives the word. Shared randomness is independent of the input and word conditional on the length. With unrestricted workspace the decoder must predict the final ordered edge label, with success guaranteed separately for each input and word. Let $b_s$ be the expected largest label multiplicity in a uniform sample of $s$ states without replacement. Each of the $d$ labels occurs $M/d$ times. Put $b_0=0$.

\begin{theorem}[Whole-word decoding]\label{th:offline}
For $q\ge4$ the exact worst-case success in this model is
\[
 \frac1M\max_{\substack{s_1+\cdots+s_K=M\\s_i\ge0\ \mathrm{integral}}}\ \sum_{i=1}^K b_{s_i} .
\]
\end{theorem}
\begin{proof}
Test with a uniform state and independent uniform element of $H$, choosing equal-length representatives before the test. Fixing the tape partitions the orbit into message cells. For each cell and word, the best output is a most frequent label on its image; this is the standard plurality step in random access codes \cite[Lemma 1(a)]{kempeAlves}. The alternating group is transitive on subsets of any fixed size: a map of wrong parity can be corrected by a transposition within the image subset or its complement, whichever has size at least two. The mean score from a cell of size $s$ is thus $b_s/M$. This bounds minimum success, including after averaging over tapes.

Conversely sample a uniform ordered partition of the optimising sizes, using a shared seed. Send the cell index. On the image of that cell, output a plurality label, breaking ties uniformly with coins independent of the partition. For each fixed input and word the chance of lying in cell $i$ is $s_i/M$. Given membership in a nonempty cell, the image is uniform among $s_i$-subsets containing the given image point. The chance that this point's label wins is the same for every point by balance of the label fibres and uniform tie-breaking. Averaging over the point therefore gives $b_{s_i}/s_i$. Summing over $i$ proves the formula. In this symmetrisation by shared randomness (cf.~\cite{kempeALMO,kempeKMR}), the partition is independent of the word and the sample is drawn without replacement.
\end{proof}

\subsection{An exact 17-bit separation}
Number the rim of a five-vertex wheel cyclically. At each step join a new vertex to a rim vertex and its two rim neighbours. The new vertex takes the old one's slot on the rim. Repeat $0,2,1,3$ four times, then anchor the four rim vertices.

Enumerating proper four-colourings in vertex order gives $M=147384$. Component searches give all 24 transitions, whose graph is connected. Partition by rim list and refine each class by the classes of its 24 successors. After $j$ rounds two colourings agree in this partition precisely when no word of length at most $j$ distinguishes them. The 60 initial classes split into singletons in 21 rounds, so there are $M$ observable states.

Take $K=2^{17}=131072<M$. The two observations have the same state space but different online optima: Theorem~\ref{th:single} gives $1/60$ for the full rim and $1/12$ for one ordered edge. The rim fibres have unequal sizes since $60\nmid M$. For the \emph{edge} the $d=12$ fibres are balanced, and the exact whole-word value is
\[
 \frac{366788729875491558139655609}{403306747661262679463571576}
 =0.9094534916721933\ldots .
\]
To certify the optimum, it suffices to consider exactly $K$ nonempty cells: splitting a cell cannot reduce the sum of plurality scores. For $s\ge1$ put $\rho=(b_7-1)/6$ and $\ell_s=(s-1)\rho-(b_s-1)$. The excess $\sum(s-1)=M-K=16312$ is fixed. Maximising the sum is equivalent to minimising $\sum\ell_s$.

For $1\le s\le80$ the accompanying exact-arithmetic program evaluates
\[
 b_s=s-\frac{1}{\binom Ms}\sum_{j=1}^{s-1}[x^s]
 \left(\sum_{i=0}^{j}\binom{M/d}{i}x^i\right)^d .
\]
Indeed the coefficient counts samples with maximum multiplicity at most $j$. The finite checks give $\ell_1=\ell_7=0$, $0<\ell_6<\ell_8$, and $\ell_s>2\ell_6$ for every remaining size through 80. For $s\ge81$, centre the sample label-count vector at $s\mathbf1/d$. Its expected squared norm is $s(1-1/d)(M-s)/(M-1)$ by the hypergeometric variance formula. Cauchy--Schwarz with $e_j-\mathbf1/d$, then Jensen, gives
\[
 \frac{b_s-1}{s-1}\le \frac1d+\frac{1-1/d}{1+\sqrt s}\le\frac7{40}.
\]
The program checks $80(\rho-7/40)>2\ell_6$. Therefore a better partition could use only sizes $1,6,7,8$. Since $16312\equiv4\pmod6$, at least two cells of size 6 or 8 are required. Two of size 6 suffice, with 2717 of size 7 and 128353 singletons. This certifies the displayed edge optimum using rational arithmetic throughout.

\section{Proofs and finite checks}
The Lean proofs cover Theorems~\ref{th:image}--\ref{th:offline}. For the online optima they use backward success profiles and compactness. A separate argument verifies the posterior contraction~\eqref{eq:contraction} and its finite-horizon consequence. For the 21-vertex disk the formal results include the 60 attainable rim lists, the online optimum $1/60$ and the exact edge optima, including whole-word decoding with the length announced. The fixed-point-ratio argument and the comparison with coset tracking are not needed for these proofs. The supplement also checks the generator calculations, including the $K_4$ command subsets.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.

\renewcommand{\bibliofont}{\normalfont\normalsize}
\bibliographystyle{amsplain}
\bibliography{kempe-prior}

@article{kempeBonamy,
  author = {Bonamy, Marthe and Bousquet, Nicolas and Feghali, Carl and Johnson, Matthew},
  title = {{On a conjecture of Mohar concerning Kempe equivalence of regular graphs}},
  year = {2019},
  journal = {Journal of Combinatorial Theory, Series B},
  volume = {135},
  pages = {179--199},
  doi = {10.1016/j.jctb.2018.08.002},
  eprint = {1510.06964},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1510.06964}
}

@misc{kempeGonze,
  author = {Gonze, Fran\c{c}ois and Gusev, Vladimir V. and Gerencs\'er, Bal\'azs and Jungers, Rapha\"el M. and Volkov, Mikhail V.},
  title = {{On the Interplay Between Babai and \v{C}ern\'y's Conjectures}},
  year = {2017},
  doi = {10.1007/978-3-319-62809-7_13},
  eprint = {1704.04047},
  archivePrefix = {arXiv},
  howpublished = {\emph{Developments in Language Theory}, Springer, pp.~185--197},
  note = {\href{https://doi.org/10.1007/978-3-319-62809-7_13}{doi:10.1007/978-3-319-62809-7\_13}},
  url = {https://arxiv.org/abs/1704.04047}
}

@article{kempeACS,
  author = {Ara\'ujo, Jo\~ao and Cameron, Peter J. and Steinberg, Benjamin},
  title = {{Between primitive and 2-transitive: Synchronization and its friends}},
  year = {2017},
  journal = {EMS Surveys in Mathematical Sciences},
  volume = {4},
  number = {2},
  pages = {101--184},
  doi = {10.4171/EMSS/4-2-1},
  eprint = {1511.03184},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1511.03184}
}

@article{kempeDavies,
  author = {Davies, Sylvie},
  title = {{Primitivity, Uniform Minimality, and State Complexity of Boolean Operations}},
  year = {2018},
  journal = {Theory of Computing Systems},
  volume = {62},
  number = {8},
  pages = {1952--2005},
  doi = {10.1007/s00224-018-9859-0},
  eprint = {1702.00877v3},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1702.00877v3}
}

@article{kempeAW,
  author = {Adenbaum, Ben and Wilson, Alexander},
  title = {{Coloring Groups}},
  year = {2024},
  journal = {Discrete Mathematics and Theoretical Computer Science},
  volume = {26},
  number = {2},
  pages = {\#9},
  doi = {10.46298/dmtcs.12753},
  eprint = {2312.03092},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2312.03092}
}

@misc{kempeCashen,
  author = {Cashen, Christopher H.},
  title = {{Biggs tree groups}},
  year = {2026},
  howpublished = {Ars Mathematica Contemporanea, online first},
  doi = {10.26493/1855-3974.3793.1fa},
  eprint = {2511.13292},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2511.13292},
  note = {\href{https://doi.org/10.26493/1855-3974.3793.1fa}{doi:10.26493/1855-3974.3793.1fa}}
}

@article{kempeStriker,
  author = {Striker, Jessica},
  title = {{Rowmotion and generalized toggle groups}},
  year = {2018},
  journal = {Discrete Mathematics and Theoretical Computer Science},
  volume = {20},
  number = {1},
  pages = {\#17},
  doi = {10.23638/DMTCS-20-1-17},
  eprint = {1601.03710},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1601.03710}
}

@article{kempeBloom,
  author = {Bloom, Jonathan S. and Saracino, Dan},
  title = {{Transitive generalized toggle groups containing a cycle}},
  year = {2024},
  journal = {Journal of Algebraic Combinatorics},
  volume = {60},
  number = {3},
  pages = {689--700},
  doi = {10.1007/s10801-024-01348-5},
  eprint = {2310.11387},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2310.11387}
}

@article{kempeBG,
  author = {Burness, Timothy C. and Guralnick, Robert M.},
  title = {{Fixed point ratios for finite primitive groups and applications}},
  year = {2022},
  journal = {Advances in Mathematics},
  volume = {411},
  pages = {108778},
  doi = {10.1016/j.aim.2022.108778},
  eprint = {2112.03967},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2112.03967}
}

@article{kempeEFK,
  author = {Eberhard, Sean and Ford, Kevin and Koukoulopoulos, Dimitris},
  title = {{Permutations contained in transitive subgroups}},
  year = {2016},
  journal = {Discrete Analysis},
  pages = {1--34},
  doi = {10.19086/da.849},
  eprint = {1605.01068},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1605.01068},
  note = {Article 12}
}

@article{kempeScott,
  author = {Baddeley, Robert W. and Praeger, Cheryl E. and Schneider, Csaba},
  title = {{Intransitive Cartesian decompositions preserved by innately transitive permutation groups}},
  year = {2008},
  journal = {Transactions of the American Mathematical Society},
  volume = {360},
  number = {2},
  pages = {743--764},
  doi = {10.1090/S0002-9947-07-04223-7},
  url = {https://doi.org/10.1090/S0002-9947-07-04223-7}
}

@article{kempeRabin,
  author = {Rabin, Michael O.},
  title = {{Probabilistic automata}},
  year = {1963},
  journal = {Information and Control},
  volume = {6},
  pages = {230--245},
  doi = {10.1016/S0019-9958(63)90290-0},
  url = {https://doi.org/10.1016/S0019-9958(63)90290-0}
}

@article{kempeMPP,
  author = {Mereghetti, Carlo and Palano, Beatrice and Pighizzini, Giovanni},
  title = {{Note on the succinctness of deterministic, nondeterministic, probabilistic and quantum finite automata}},
  year = {2001},
  journal = {Theoretical Informatics and Applications},
  volume = {35},
  number = {5},
  doi = {10.1051/ita:2001106},
  pages = {477--490},
  url = {https://www.numdam.org/article/ITA_2001__35_5_477_0.pdf}
}

@article{kempeStable,
  author = {Ablayev, Farid and Gainutdinova, Aida and Karpinski, Marek and Moore, Cristopher and Pollett, Christopher},
  title = {{On the computational power of probabilistic and quantum branching program}},
  year = {2005},
  journal = {Information and Computation},
  volume = {203},
  number = {2},
  pages = {145--162},
  doi = {10.1016/j.ic.2005.04.003},
  url = {https://www.cs.sjsu.edu/faculty/pollett/papers/ic05.pdf}
}

@article{kempePartial,
  author = {Ablayev, Farid and Gainutdinova, Aida and Khadiev, Kamil and Yakary{\i}lmaz, Abuzer},
  title = {{Very narrow quantum OBDDs and width hierarchies for classical OBDDs}},
  year = {2016},
  journal = {Lobachevskii Journal of Mathematics},
  volume = {37},
  number = {6},
  pages = {670--682},
  doi = {10.1134/S199508021606007X},
  eprint = {1405.7849},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1405.7849},
  note = {See also arXiv:1405.7849, Remark 1}
}

@article{kempeHojny,
  author = {Hojny, C. and Spieksma, F. and Wessel, S.},
  title = {{Fairness in graph-theoretical optimization problems}},
  year = {2025},
  journal = {Discrete Applied Mathematics},
  volume = {375},
  pages = {178--192},
  doi = {10.1016/j.dam.2025.05.026},
  url = {https://doi.org/10.1016/j.dam.2025.05.026}
}

@article{kempeEP,
  author = {Easdown, David and Praeger, Cheryl E.},
  title = {{On minimal faithful permutation representations of finite groups}},
  year = {1988},
  journal = {Bulletin of the Australian Mathematical Society},
  volume = {38},
  pages = {207--220},
  doi = {10.1017/S0004972700027489},
  url = {https://doi.org/10.1017/S0004972700027489}
}

@article{kempeAlves,
  author = {Pereira Alves, Gabriel and Gigena, Nicolas and Kaniewski, J\k{e}drzej},
  title = {{Biased Random Access Codes}},
  year = {2023},
  journal = {Physical Review A},
  volume = {108},
  pages = {042608},
  doi = {10.1103/PhysRevA.108.042608},
  eprint = {2302.08494},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2302.08494}
}

@misc{kempeALMO,
  author = {Ambainis, Andris and Leung, Debbie and Man\v{c}inska, Laura and Ozols, Maris},
  title = {{Quantum Random Access Codes with Shared Randomness}},
  year = {2008},
  eprint = {0810.2937},
  archivePrefix = {arXiv},
  howpublished = {arXiv:0810.2937},
  url = {https://arxiv.org/abs/0810.2937}
}

@article{kempeKMR,
  author = {K\"onig, Robert and Maurer, Ueli and Renner, Renato},
  title = {{On the Power of Quantum Memory}},
  year = {2005},
  journal = {IEEE Transactions on Information Theory},
  volume = {51},
  number = {7},
  pages = {2391--2401},
  doi = {10.1109/TIT.2005.850087},
  eprint = {quant-ph/0305154},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/quant-ph/0305154}
}

@misc{kempeBenenson,
  author = {Benenson, Adam},
  title = {{Simulating finite-memory group trackers by coset trackers}},
  year = {2026},
  howpublished = {Zenodo preprint},
  doi = {10.5281/zenodo.25389056},
  note = {\href{https://doi.org/10.5281/zenodo.25389056}{doi:10.5281/zenodo.25389056}}
}

@misc{kempeBochert,
  author = {Schomburg, Bernd},
  title = {{Bochert's results on the minimal degree of multiply transitive permutation groups}},
  year = {2022},
  howpublished = {\href{https://arxiv.org/abs/2209.12049v1}{arXiv:2209.12049v1}}
}
\end{document}